\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,tabularx,array,xurl,needspace}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Amber}{HTML}{926018}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\hypersetup{pdftitle={Smooth marginal determination of continuous martingale limits in one extra dimension}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}

\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\divv}{div}
\newcommand{\Wsup}{\mathsf W_{2,\infty}}
\newcommand{\D}{\mathbb D}
\newcommand{\calM}{\mathcal M}
\DeclareMathOperator{\Law}{Law}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Smooth marginal determination of continuous martingale limits
in one extra dimension}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
Every continuous square-integrable $\R^d$-valued martingale law can be
approximated by marginal curves in $\R^{d+1}$ for which all martingale
fits converge to the prescribed law with a vanishing last coordinate.
The convergence is uniform over all square-integrable c\`adl\`ag fits in
quadratic transport distance for the uniform path norm. The marginal
densities may be chosen jointly real analytic and everywhere positive.
Each curve admits a strong Markov It\^o realization with a smooth,
globally bounded, uniformly elliptic covariance coefficient.

The construction adds an arbitrarily small scalar martingale to a finite
history tree. Equality in finitely many convex Jensen inequalities then
determines the complete grid law from its one-time marginals. Analytic
interpolation and Gaussian convolution preserve this determination in
the limit, while an explicit positive matrix flux supplies the diffusion
coefficient. A maximal inequality transfers finite-grid approximation to
uniform approximation of the entire path, even for discontinuous fits.

An additional coordinate is necessary for a result covering arbitrary
targets: in dimension one, Lowther's continuous fitting map prevents any
sequence of marginal curves from forcing every fit to converge to a
continuous fake Brownian motion. Thus one vanishing scalar coordinate
suffices in every dimension, and zero additional coordinates fail
already for scalar targets. In every dimension at least two, every rule
selecting martingale fits is discontinuous at a specified degenerate
Gaussian marginal curve, even along analytic elliptic approximations.
\end{abstract}
\maketitle

\section{Introduction}

One-time marginals usually admit many martingale laws. We ask whether
small perturbations of those marginals can determine a prescribed
continuous martingale law in the limit. The perturbation is allowed one
additional scalar coordinate, whose entire path vanishes in $L^2$.
We construct analytic marginal curves for which every martingale fit
has the prescribed limiting path law. In particular, any rule for
selecting a martingale from the admissible set has the same limit along
these curves.

Fix $T>0$ and write $\D_D=D([0,T];\R^D)$, equipped with its Skorokhod
Borel sigma-field. For probability laws $P,Q$ on this space define
\begin{equation}\label{eq:uniform-cost}
 \Wsup(P,Q)=\inf_{\pi\in\Pi(P,Q)}
 \left(\int\sup_{0\le t\le T}|x_t-y_t|^2\,
                 \pi(dx,dy)\right)^{1/2}.
\end{equation}
Here $\Pi(P,Q)$ denotes all probability couplings. The cost is Borel:
the supremum may be taken over rational times together with $T$.
Regular conditional laws will always be taken on the Polish Skorokhod
space. No assertion that the uniform topology on $\D_D$ is Polish is
needed. The couplings in \eqref{eq:uniform-cost} are ordinary probability
couplings and are not required to respect filtrations.

For a marginal curve $\mu=(\mu_t)_{0\le t\le T}$ in
$\mathcal P_2(\R^D)$, let $\calM(\mu)$ be the laws of all
square-integrable c\`adl\`ag martingales with these marginals. A
martingale may be adapted to any filtration satisfying the usual
conditions. Equivalently, its law is a martingale law for the completed,
right-continuous canonical filtration. Square integrability at $T$
implies integrability of the squared path maximum.

\Needspace{8\baselineskip}
\begin{maintheorem}[Universal determination in one extra dimension]
\label{thm:main}
Let $M=(M_t)_{0\le t\le T}$ be a continuous square-integrable
$\R^d$-valued martingale, with arbitrary initial law. Let $P$ be the
law of $(M,0)$ on $\D_{d+1}$. There are marginal curves
$\mu^n=(\mu_t^n)_{0\le t\le T}$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $\mu_t^n$ has a strictly positive density $\rho_n(t,x)$.
The density is jointly real analytic on a neighborhood of
$[0,T]\times\R^{d+1}$, and
$\int x\,\mu_t^n(dx)=(\E M_0,0)$.
\item There is a smooth symmetric matrix function $a_n(t,x)$ such
that, for constants $0<c_n\le C_n<\infty$,
\[
 c_n I\le a_n(t,x)\le C_n I,
 \qquad 0\le t\le T,\quad x\in\R^{d+1}.
\]
All its spatial derivatives are bounded. The strong solution of
\[
 dX_t=a_n(t,X_t)^{1/2}\,dB_t,
 \qquad \Law(X_0)=\mu_0^n,
\]
is a time-inhomogeneous strong Markov martingale with marginal curve
$\mu^n$.
\item Uniformly over every square-integrable c\`adl\`ag martingale
fit,
\begin{equation}\label{eq:main-convergence}
 \sup_{Q\in\calM(\mu^n)}\Wsup(Q,P)\longrightarrow0.
\end{equation}
In particular, if $Z_t=x_t^{d+1}$ is the last coordinate,
\begin{equation}\label{eq:tag-vanishing}
 \sup_{Q\in\calM(\mu^n)}
       \E_Q\sup_{0\le t\le T}|Z_t|^2\longrightarrow0.
\end{equation}
\end{enumerate}
\end{maintheorem}

The ellipticity, upper bounds and derivative bounds are asserted
separately for each $n$. They may degenerate along the approximation.
The theorem gives convergence in probability under suitable couplings
for the uniform path norm, and hence weak Skorokhod convergence. The
continuous It\^o realizations converge weakly on
$C([0,T];\R^{d+1})$ with its uniform topology. It also follows that
\begin{equation}\label{eq:marginal-convergence}
 \sup_{0\le t\le T}
 W_2\bigl(\mu_t^n,\Law(M_t,0)\bigr)\longrightarrow0.
\end{equation}

The extra coordinate is a substantive part of the conclusion. We use
Lowther's continuity theorem to make this precise.

\begin{maintheorem}[Scalar obstruction without an extra coordinate]
\label{thm:obstruction}
There exist $T>0$ and a continuous square-integrable real martingale
$M$ with $\Law(M_t)=N(0,t)$ such that the following is impossible:
a sequence of weakly continuous scalar marginal curves
$\mu^n_t\in\mathcal P_2(\R)$, increasing in convex order, for which
\[
 \sup_{Q\in\calM(\mu^n)}\Wsup(Q,\Law(M))\longrightarrow0.
\]
More generally, if $W_1(\mu_t^n,N(0,t))\to0$ for every $t$, one
cannot require every sequence of fits to converge even in
finite-dimensional distributions to this $M$. If all the $\mu_t^n$
have convex support, the obstruction already applies to continuous
strong Markov fits.
\end{maintheorem}

\subsection{Relation to earlier work}

Lowther proved that every weakly continuous scalar family increasing in
convex order has a unique almost-continuous diffusion fit, and that this
fitting map is continuous under pointwise convergence of call-price
functions \cite[Theorems 1.3--1.4]{Lowther}. His result will supply
the obstruction in Theorem~\ref{thm:obstruction}. Continuous fake
Brownian martingales show that the full martingale class contains laws
beyond this canonical fit. We use the continuous Markov example of
Beiglb\"ock, Lowther, Pammer and Schachermayer
\cite[Theorem 1.1]{BLPS}; their Theorem 2.2 also records the continuous
strong Markov fitting theorem for marginals with convex support.

Nutz, Wang and Zhang construct backward deterministic martingales with
prescribed atomless scalar marginals
\cite[Definition 3.5 and Corollary 3.6]{NWZ}. Their current state
determines the complete discrete history. The finite construction here
uses the same literal history-recovery property, while retaining a
prescribed finite martingale tree in the first $d$ coordinates. An
arbitrarily small added coordinate makes that tree the unique
martingale coupling of its finite-grid marginals. The uniqueness,
rather than backward determinism alone, makes compactness control all
nearby fits.

Mimicking results provide a different relevant comparison. Brunick and
Shreve construct SDE solutions matching the one-time laws of an It\^o
process and suitable path functionals
\cite[Theorem 3.6]{BS}; their discussion and Corollary 3.13 identify
conditions that give strong Markov realizations. Our diffusion
realization follows from a direct covariance flux and the classical
well-posedness theory, with Trevisan's superposition theorem
\cite[Theorem 2.5]{Trevisan} identifying the prescribed marginals.
The conclusion in Theorem~\ref{thm:main} concerns the entire class of
fits and its complete limiting path law. No regularity of the target
martingale's quadratic variation is assumed.

This question arose while studying the prescribed-marginal and Bass
constructions in \cite{Ercan}. The proof below is independent of a Bass
representation and of any optimality criterion.

\begin{table}[t]
\centering\small
\caption{The ingredients and the property each one retains.}
\label{tab:proof}
\begin{tabularx}{\textwidth}{@{}p{.24\textwidth}X p{.19\textwidth}@{}}
\toprule
Construction & Exact property & Reference\\
\midrule
Finite conditional expectations & Martingale property and arbitrarily
small quadratic grid error & Lemma~\ref{lem:finite-tree}\\
One scalar coordinate & Unique full grid law, including its history &
Lemma~\ref{lem:tags}\\
Logistic interpolation and Gaussian convolution & Positive analytic
densities and a bounded elliptic diffusion &
Proposition~\ref{prop:analytic}\\
Maximal inequality & Uniform path control for every
c\`adl\`ag fit & Lemma~\ref{lem:maximal}\\
\bottomrule
\end{tabularx}
\end{table}

\section{Finite histories determined by one scalar coordinate}

A finite filtered probability space gives a tree whose level-$i$ nodes
are the positive-probability atoms of its time-$i$ sigma-field. Each
node has one parent. A martingale constant on the atoms is therefore
specified by node positions and edge probabilities satisfying the
barycenter equations.

\begin{lemma}[Finite tree approximation]\label{lem:finite-tree}
Let $\Pi=\{0=t_0<\cdots<t_m=T\}$ and let $M$ be a
square-integrable martingale. For every $\delta>0$ there are finite,
nested sigma-fields $\mathcal G_i\subset\mathcal F_{t_i}$ and a
finite-tree martingale
\[
 Y_i=\E[M_T\mid\mathcal G_i],\qquad 0\le i\le m,
\]
on the same probability space such that
\[
 \E\max_{0\le i\le m}|Y_i-M_{t_i}|^2<\delta^2.
\]
Moreover $\E Y_i=\E M_0$ for every $i$.
\end{lemma}
\begin{proof}
Choose finite-valued Borel quantizers $q_i(M_{t_i})$ with squared
$L^2$ error less than $\delta^2/(m+1)$. This is possible by first
truncating and then partitioning a bounded box. Let $\mathcal G_i$
be generated by the quantizers at times $0,\ldots,i$.
Since $\mathcal G_i\subset\mathcal F_{t_i}$,
\[
 Y_i=\E[M_{t_i}\mid\mathcal G_i].
\]
The conditional expectation minimizes squared error among
$\mathcal G_i$-measurable random vectors. Summing the resulting
error bounds proves the assertion. The tower property proves the
martingale and mean identities.
\end{proof}

\begin{lemma}[An arbitrarily small coordinate determines the tree]
\label{lem:tags}
Let $(Y_i,\mathcal G_i)_{i=0}^m$ be a finite-tree martingale in
$\R^d$. For every $\eta>0$ there is a real martingale
$(Z_i,\mathcal G_i)_{i=0}^m$ such that
\[
 |Z_i|\le\eta,\qquad \E Z_i=0,
\]
and the martingale law of $((Y_i,Z_i))_{i=0}^m$ is the unique
martingale law with its one-time marginals. At each level the value of
$Z_i$ determines the history through that level.
\end{lemma}
\begin{proof}
Assign distinct numbers $z_v$ to the initial atoms, with probability
weighted mean zero, inside $(-\eta,\eta)$. Around these numbers
choose pairwise disjoint open intervals with closures in
$(-\eta,\eta)$.

Proceed through the levels. If the children of a node $v$ have
conditional probabilities $p_1,\ldots,p_k$, choose distinct offsets
$u_1,\ldots,u_k$ satisfying $\sum_jp_ju_j=0$. For instance take
$u_j=j-\sum_\ell p_\ell\ell$. Scale these offsets by a sufficiently
small positive constant and set the child labels to
$z_v+\lambda_vu_j$, inside the interval already assigned to $v$.
For a single child take the same label as the parent. Choose disjoint
small intervals around the child labels with closures inside the
parent interval. The finite recursion defines $Z$ and proves its
martingale property and bound. Distinct labels within every level
identify its atoms and therefore their ancestors.

It remains to prove uniqueness from the marginals. Fix a step
$i\to i+1$ and order the parent intervals from left to right.
For each gap choose a cut $a$ and put
$\phi_a(z)=(z-a)_+$. This convex function is affine on every parent
interval. Since the constructed children of each parent lie within
that interval and have mean $z_v$,
\begin{equation}\label{eq:kink-equality}
 \E\phi_a(Z_{i+1})=\E\phi_a(Z_i).
\end{equation}
Every martingale coupling of the same marginals has nonnegative
conditional Jensen defects for $\phi_a$. Their expectation is zero
by \eqref{eq:kink-equality}, so all the defects vanish. If a parent
label is below $a$, this forces its child label to be at most $a$.
If it is above $a$, the identity
$(z-a)_+-(z-a)=(a-z)_+$ forces its child label to be at least $a$.
There are no child labels in the chosen gaps.

Consequently each child can only come from its prescribed parent.
The parent is a deterministic function of the child, and the child's
marginal fixes the joint law of the pair. Applying this conclusion at
every step shows that the last node determines the complete path and
that its marginal fixes the full grid law. This applies to couplings
of the vector coordinates as well: every tagged scalar value already
identifies the complete vector node.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.25cm,y=1cm,>=Stealth,font=\small]
\fill[Teal!6] (-2.8,.1) rectangle (-1.2,2.1);
\fill[Blue!6] (-.8,.1) rectangle (.8,2.1);
\fill[Amber!7] (1.2,.1) rectangle (2.8,2.1);
\draw[Ink!30] (-3.2,.55)--(3.3,.55);
\draw[Ink!30] (-3.2,1.65)--(3.3,1.65);
\node[anchor=east] at (-3.3,1.65) {parents};
\node[anchor=east] at (-3.3,.55) {children};
\draw[Coral,dashed] (-1,-.12)--(-1,2.12);
\draw[Coral,dashed] (1,-.12)--(1,2.12);
\node[Coral] at (-1,-.38) {$a_1$};
\node[Coral] at (1,-.38) {$a_2$};
\foreach \x/\c in {-2/Teal,0/Blue,2/Amber}{
 \fill[\c] (\x,1.65) circle (2pt);
 \fill[\c] (\x-.42,.55) circle (2pt);
 \fill[\c] (\x+.42,.55) circle (2pt);
 \draw[\c,->] (\x,1.58)--(\x-.40,.62);
 \draw[\c,->] (\x,1.58)--(\x+.40,.62);
}
\node[anchor=west,align=left,text width=2.1cm] at (3.55,1.15)
 {Each interval retains its parent\newline barycenter.};
\node[align=center,text width=12cm] at (.35,-1)
 {$\E(Z_{i+1}-a_j)_+=\E(Z_i-a_j)_+$ forces every fit
 to respect the same cuts.};
\end{tikzpicture}
\caption{A scalar coordinate records the finite history. The shaded
intervals separate parent families. Equality in the convex tests at
the cuts forbids a martingale coupling from assigning a child to a
different family. Smaller disjoint intervals can be inserted
recursively. The entire diagram can be scaled into any prescribed
neighborhood of zero.}
\label{fig:tags}
\end{figure}

For probability laws $\nu_0,\ldots,\nu_m$ in
$\mathcal P_2(\R^D)$, write
$\calM_\Pi(\nu_0,\ldots,\nu_m)$ for the set of martingale laws on
$(\R^D)^{m+1}$. On this product we use the ordinary $W_2$ distance
for the Euclidean product norm.

\begin{lemma}[Stability at a unique grid law]\label{lem:singleton}
Suppose $\calM_\Pi(\nu_0,\ldots,\nu_m)=\{R\}$. If
$W_2(\nu_i^n,\nu_i)\to0$ for every $i$, then
\[
 \sup_{R_n\in\calM_\Pi(\nu_0^n,\ldots,\nu_m^n)}
               W_2(R_n,R)\longrightarrow0
\]
along indices for which the sets are nonempty.
\end{lemma}
\begin{proof}
Consider any choice of $R_n$. Tightness of the finitely many
coordinate marginals gives tightness of the joint laws. Their
coordinate squared norms are uniformly integrable because the
marginals converge in $W_2$. The squared product norm is therefore
uniformly integrable as well. Along any weakly convergent subsequence,
the limit has marginals $\nu_i$.

To pass the martingale identities to the limit, test
$x_{i+1}-x_i$ against a bounded continuous function of
$x_0,\ldots,x_i$ and truncate the increment. Uniform integrability
removes the truncation. A monotone-class argument gives all bounded
measurable past tests. The limit is thus $R$ by uniqueness.
The product second moments converge since they equal the sums of the
coordinate second moments. Hence the convergence is in $W_2$.
If the displayed supremum failed to tend to zero, a sequence of
couplings witnessing that failure would contradict the argument.
\end{proof}

\section{Analytic marginal curves and bounded elliptic diffusions}

We now give an explicit regularization of any finite-tree martingale.
This part does not require uniqueness of its grid law.

Let $\nu_i$ be the law of its level-$i$ vector $\xi_i\in\R^D$.
For an edge from a parent $v$ to a child $w$, write $p_w$ for the
unconditional probability of $w$, and write
$h_{vw}=\xi_w-\xi_v$. Define a finite positive semidefinite
matrix-valued measure by
\begin{equation}\label{eq:chord-flux}
 Q_i=2\sum_{v\to w}p_w
       \int_0^1(1-r)h_{vw}h_{vw}^{\mathsf T}
                  \delta_{\xi_v+rh_{vw}}\,dr,
 \qquad 1\le i\le m,
\end{equation}
where the sum is over edges between levels $i-1$ and $i$.

\begin{lemma}[A positive covariance flux]\label{lem:flux}
In the sense of distributions,
\begin{equation}\label{eq:flux-identity}
 \frac12\divv\divv Q_i=\nu_i-\nu_{i-1}.
\end{equation}
Moreover
\[
 \int Q_i(dx)=\E[(\xi_i-\xi_{i-1})
                      (\xi_i-\xi_{i-1})^{\mathsf T}].
\]
\end{lemma}
\begin{proof}
Taylor's formula along a segment gives, for $f\in C_c^\infty$,
\[
 f(\xi_w)-f(\xi_v)-\nabla f(\xi_v)\cdot h_{vw}
 =\int_0^1(1-r)h_{vw}^{\mathsf T}
                  D^2f(\xi_v+rh_{vw})h_{vw}\,dr.
\]
After weighting the edges by $p_w$, the linear terms cancel by
the parent barycenter equations. This proves
\eqref{eq:flux-identity}. Integrating \eqref{eq:chord-flux} and
using $2\int_0^1(1-r)\,dr=1$ proves the matrix-mass identity.
\end{proof}

Choose $s_i\in(t_{i-1},t_i)$ and put
\[
 F_\lambda(u)=(1+e^{-u/\lambda})^{-1},\qquad
 \alpha_i(t)=F_\lambda(t-s_i),\qquad \lambda>0.
\]
Define
\begin{equation}\label{eq:weights}
 w_0=1-\alpha_1,\quad
 w_i=\alpha_i-\alpha_{i+1}\ (1\le i<m),\quad
 w_m=\alpha_m.
\end{equation}
All weights are strictly positive and sum to one. Set
\begin{align}
 \nu_t^\lambda
 &=\sum_{i=0}^m w_i(t)\nu_i
   =\nu_0+\sum_{i=1}^m\alpha_i(t)(\nu_i-\nu_{i-1}),
       \label{eq:analytic-mixture}\\
 Q_t^\lambda&=\sum_{i=1}^m\alpha_i'(t)Q_i.
       \label{eq:time-flux}
\end{align}
Every $\alpha_i'$ is positive. Thus $\nu_t^\lambda$ is increasing
in convex order, and its distributional derivative is
$\frac12\divv\divv Q_t^\lambda$.

Let $g_v$ denote the density of $N(0,vI_D)$. For $\varepsilon>0$
take $v(t)=\varepsilon(1+t)$ and put
\begin{align}
 \rho^{\lambda,\varepsilon}(t,x)
   &=(\nu_t^\lambda*g_{v(t)})(x),\label{eq:density}\\
 a^{\lambda,\varepsilon}(t,x)
   &=\varepsilon I_D+
       \frac{(Q_t^\lambda*g_{v(t)})(x)}
            {\rho^{\lambda,\varepsilon}(t,x)}.
       \label{eq:covariance}
\end{align}
Convolution of a matrix measure is entrywise, and the quotient in
\eqref{eq:covariance} divides every matrix entry by the scalar density.

\begin{proposition}[Analytic regularization with a bounded covariance]
\label{prop:analytic}
For each fixed finite tree, $\lambda>0$ and $\varepsilon>0$,
\eqref{eq:density} is a strictly positive, jointly real analytic
probability density on a neighborhood of
$[0,T]\times\R^D$. Its covariance coefficient
\eqref{eq:covariance} is smooth and satisfies
\[
 \varepsilon I_D\le a^{\lambda,\varepsilon}(t,x)
          \le C_{\lambda,\varepsilon}I_D
\]
for some finite constant. Every spatial derivative is bounded,
uniformly in $(t,x)\in[0,T]\times\R^D$.
The strong Markov martingale solving the SDE with covariance
$a^{\lambda,\varepsilon}$ and initial density
$\rho^{\lambda,\varepsilon}(0,\cdot)$ has marginal density
$\rho^{\lambda,\varepsilon}(t,\cdot)$ at every time. Finally,
\begin{equation}\label{eq:grid-smoothing}
 W_2\bigl(\rho^{\lambda,\varepsilon}(t_i,x)\,dx,
                \nu_i\bigr)\longrightarrow0
 \quad(0\le i\le m)
\end{equation}
as $(\lambda,\varepsilon)\to(0,0)$.
\end{proposition}
\begin{proof}
The finite Gaussian mixture \eqref{eq:density} is strictly positive
and real analytic. The same regularity holds for the convolution of
the compactly supported chord measures in \eqref{eq:time-flux};
differentiation is justified locally by their compact support.
The variance $v(t)$ stays positive on a neighborhood of $[0,T]$.
The nonnegative matrix flux gives the lower covariance bound.

For the upper bound, let $a,b$ be the endpoints of an edge and
$z=(1-r)a+rb$. The Gaussian identity and the weighted
arithmetic--geometric mean inequality give
\begin{align}
 g_v(x-z)
 &=g_v(x-a)^{1-r}g_v(x-b)^r
       \exp\!\left(\frac{r(1-r)|a-b|^2}{2v}\right)\notag\\
 &\le \exp\!\left(\frac{|a-b|^2}{8\varepsilon}\right)
                  \bigl(g_v(x-a)+g_v(x-b)\bigr),
       \qquad v\ge\varepsilon.\label{eq:gaussian-chord}
\end{align}
For fixed $\lambda$, every weight $w_i(t)$ has a strictly positive
minimum on $[0,T]$. Every node has positive probability. Therefore
the denominator in \eqref{eq:covariance} dominates a fixed positive
multiple of the Gaussian at every endpoint of every edge. The finite
sum in \eqref{eq:chord-flux}, the bound
\eqref{eq:gaussian-chord}, and the boundedness of $\alpha_i'$ give
a uniform upper bound for
\[
 \frac{\tr(Q_t^\lambda*g_{v(t)})(x)}
      {\rho^{\lambda,\varepsilon}(t,x)}.
\]
A positive semidefinite matrix is bounded by its trace times the
identity, proving the asserted matrix bound.

To check the derivative bounds without powers of $x$, cancel the
common Gaussian factor. If $R$ bounds all chord supports, write
\[
 D_t(x)=\int e^{x\cdot y/v-|y|^2/(2v)}\nu_t^\lambda(dy),
 \qquad
 H_t(x)=\int e^{x\cdot y/v-|y|^2/(2v)}Q_t^\lambda(dy).
\]
Then the quotient in \eqref{eq:covariance} is $H_t/D_t$.
For every multi-index $\beta$,
\[
 |\partial^\beta D_t(x)|\le (R/\varepsilon)^{|\beta|}D_t(x),
 \qquad
 \|\partial^\beta H_t(x)\|
   \le (R/\varepsilon)^{|\beta|}\tr H_t(x).
\]
Differentiate $H_t=(H_t/D_t)D_t$. Induction on $|\beta|$,
together with the already proved bound for $\tr H_t/D_t$, proves
boundedness of all spatial derivatives of $H_t/D_t$.

Since $\partial_v g_v=\frac12\Delta g_v$, equations
\eqref{eq:flux-identity}--\eqref{eq:covariance} give the exact
Fokker--Planck equation
\begin{equation}\label{eq:FP}
 \partial_t\rho^{\lambda,\varepsilon}
  =\frac12\sum_{j,k=1}^D
       \partial_{jk}\bigl(a_{jk}^{\lambda,\varepsilon}
                           \rho^{\lambda,\varepsilon}\bigr).
\end{equation}
The principal square root of $a^{\lambda,\varepsilon}$ is bounded
and globally Lipschitz in space, uniformly over $t\in[0,T]$:
the matrix spectrum lies in a compact subset of $(0,\infty)$ and
the first derivatives of $a^{\lambda,\varepsilon}$ are bounded.
The usual Picard construction and pathwise uniqueness therefore
give a nonexplosive strong solution, unique in law. Its transition
family is strong Markov. Its bounded diffusion coefficient makes it
a square-integrable martingale for the stated initial law.

To identify its one-time laws, apply Trevisan's superposition theorem
\cite[Theorem 2.5]{Trevisan} to \eqref{eq:FP}.
The curve is narrowly continuous, and
\[
 \int_0^T\int\|a^{\lambda,\varepsilon}(t,x)\|
                  \rho^{\lambda,\varepsilon}(t,x)\,dx\,dt<\infty
\]
by the uniform coefficient bound. The theorem supplies a continuous
martingale-problem solution with exactly these marginals. Uniform
ellipticity converts that solution to a weak SDE solution by the
usual Brownian representation; uniqueness in law identifies it with
the strong solution already constructed.

At a grid time $t_i$, the choice $s_j\in(t_{j-1},t_j)$ gives
$\alpha_j(t_i)\to\mathbf1_{\{j\le i\}}$ as
$\lambda\downarrow0$. Hence $\nu_{t_i}^\lambda\to\nu_i$ on a
common finite support, including convergence of second moments.
Adding an independent $N(0,\varepsilon(1+t_i)I_D)$ changes the
squared $W_2$ distance by at most $D\varepsilon(1+t_i)$.
This proves \eqref{eq:grid-smoothing}.
\end{proof}

\begin{remark}\label{rem:boundedness}
Strict positivity of every interpolation weight is useful twice: it
gives a positive analytic density and it lets all edge-endpoint
Gaussians control the covariance quotient uniformly in space.
The parameters may be chosen after the finite tree has been fixed.
No estimate uniform in the number of nodes or the separation between
their scalar labels is required.
\end{remark}

\section{From finite-grid determination to the complete path law}

For a path $x$ and a partition $\Pi$, set
\[
 J_\Pi(x)=\max_{0\le i<m}|x_{t_{i+1}}-x_{t_i}|,
 \qquad
 O_\Pi(x)=\max_{0\le i<m}
               \sup_{t_i\le t\le t_{i+1}}|x_t-x_{t_i}|.
\]
Both functions are Borel on Skorokhod space. Their second moments
exist under every square-integrable martingale law.

\begin{lemma}[One maximal estimate for all grid intervals]
\label{lem:maximal}
For every square-integrable c\`adl\`ag martingale $N$ in a Euclidean
space,
\begin{equation}\label{eq:maximal}
 \|O_\Pi(N)\|_{L^2}\le2\|J_\Pi(N)\|_{L^2}.
\end{equation}
\end{lemma}
\begin{proof}
Put $J=J_\Pi(N)$ and take the c\`adl\`ag version of the
nonnegative martingale $H_t=\E[J\mid\mathcal F_t]$.
For $t_i\le t\le t_{i+1}$, conditional Jensen gives
\[
 |N_t-N_{t_i}|
 =\left|\E[N_{t_{i+1}}-N_{t_i}\mid\mathcal F_t]\right|
 \le\E[J\mid\mathcal F_t]=H_t.
\]
The bound holds simultaneously at rational times and at grid
endpoints, and then everywhere by right continuity. Thus
$O_\Pi(N)\le\sup_tH_t$. Doob's $L^2$ inequality gives
$\|\sup_tH_t\|_2\le2\|H_T\|_2=2\|J\|_2$.
\end{proof}

\begin{proposition}[A quadratic path bound from a grid coupling]
\label{prop:path-bound}
Let $N$ be a square-integrable c\`adl\`ag martingale and let $X$ be
a continuous process with $\E\sup_{t\le T}|X_t|^2<\infty$, both
with values in $\R^D$.
Suppose their grid laws admit a coupling for which
\[
 e=\left(\E\max_{0\le i\le m}|N_{t_i}-X_{t_i}|^2\right)^{1/2}.
\]
Then
\begin{equation}\label{eq:path-bound}
 \Wsup(\Law(N),\Law(X))
       \le3\|O_\Pi(X)\|_{L^2}+5e.
\end{equation}
\end{proposition}
\begin{proof}
Disintegrate the path laws given their grid evaluations, and use
these conditional laws to extend the chosen grid coupling to a
coupling of the complete paths. This operation is performed on
Skorokhod space, where regular conditional laws exist. It need not
preserve the martingale property under the joint filtration; the
maximal estimate is a statement about each marginal path law.

Under this coupling,
\[
 J_\Pi(N)\le J_\Pi(X)
          +2\max_i|N_{t_i}-X_{t_i}|,
 \qquad J_\Pi(X)\le O_\Pi(X).
\]
Also
\[
 \sup_t|N_t-X_t|
 \le O_\Pi(N)+O_\Pi(X)+\max_i|N_{t_i}-X_{t_i}|.
\]
Apply the $L^2$ triangle inequality and Lemma~\ref{lem:maximal}.
The right side is at most
$2(\|O_\Pi(X)\|_2+2e)+\|O_\Pi(X)\|_2+e$, proving
\eqref{eq:path-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose partitions $\Pi_n$ with mesh tending to zero, and write
$X=(M,0)$. Since $M$ is continuous,
$O_{\Pi_n}(X)\to0$ almost surely. Moreover
$O_{\Pi_n}(X)^2\le4\sup_t|M_t|^2$, whose expectation is finite
by Doob's inequality. Therefore
\begin{equation}\label{eq:target-modulus}
 \|O_{\Pi_n}(X)\|_2\longrightarrow0.
\end{equation}

Fix any positive sequence $\delta_n\to0$. By
Lemma~\ref{lem:finite-tree}, choose a finite-tree martingale $Y^n$
whose quadratic maximum grid error relative to $M$ is below
$\delta_n$. Add the scalar martingale from Lemma~\ref{lem:tags},
with $\eta=\delta_n$. Write $\nu_i^n$ for the tagged marginals
and $R_n$ for their unique martingale grid law. The original coupling
of the tree to $M$ gives
\begin{equation}\label{eq:tree-error}
 \left(\E\max_i|(Y_i^n,Z_i^n)-(M_{t_i},0)|^2\right)^{1/2}
       \le2\delta_n.
\end{equation}

Apply Proposition~\ref{prop:analytic} to this fixed tree. Its
regularized grid marginals converge to $\nu_i^n$ as
$(\lambda,\varepsilon)\to(0,0)$. By
Lemma~\ref{lem:singleton}, choose
$\lambda_n,\varepsilon_n>0$, with $\varepsilon_n\le\delta_n^2$,
so that every martingale coupling of the regularized grid marginals
is within $\delta_n$ of $R_n$ in the ordinary product $W_2$
distance. These sets are nonempty by the diffusion realization.
Let $\mu_t^n$ be the resulting complete analytic curve.

Every $Q\in\calM(\mu^n)$ restricts to one of these grid
couplings. A coupling close to $R_n$, combined with
\eqref{eq:tree-error} by the gluing lemma, therefore couples its
grid law to that of $X$ with quadratic maximum grid error at most
$3\delta_n$ (or arbitrarily close to this bound if an infimum is
used). Proposition~\ref{prop:path-bound} gives, uniformly in $Q$,
\[
 \Wsup(Q,P)
       \le3\|O_{\Pi_n}(X)\|_2+15\delta_n.
\]
Together with \eqref{eq:target-modulus}, this proves
\eqref{eq:main-convergence}.

The mean and the analytic and diffusion properties follow from the
construction. For completeness the last coordinate has a direct
bound, independent of the grid comparison. The scalar coordinate of
every atom of $\nu_T^{\lambda_n}$ lies in
$[-\delta_n,\delta_n]$ and has mean zero. Gaussian convolution
adds variance $\varepsilon_n(1+T)$. Hence every fit satisfies
\begin{equation}\label{eq:explicit-tag-bound}
 \E_Q\sup_{0\le t\le T}|Z_t|^2
 \le4\E_Q|Z_T|^2
 \le4\bigl(\delta_n^2+\varepsilon_n(1+T)\bigr)
 \longrightarrow0.
\end{equation}
This proves \eqref{eq:tag-vanishing}.
\end{proof}

\begin{corollary}[All selections and Lipschitz path costs]
\label{cor:selections}
For the marginal curves of Theorem~\ref{thm:main}, every selection
$Q_n\in\calM(\mu^n)$ converges to $P$ in $\Wsup$.
If $F:\D_{d+1}\to\R$ is Borel and $L$-Lipschitz for the uniform
norm, then
\[
 \sup_{Q\in\calM(\mu^n)}
       |\E_QF-\E_PF|
 \le L\sup_{Q\in\calM(\mu^n)}\Wsup(Q,P)\longrightarrow0.
\]
In particular, the supremum and infimum of this path cost over all
martingale fits converge to the same prescribed value.
\end{corollary}
\begin{proof}
A uniformly Lipschitz function has at most linear growth in the path
maximum. The expectations exist by the $L^2$ maximal bound. Apply
the Lipschitz inequality under any coupling and use
Cauchy--Schwarz, then take the coupling infimum and the fit supremum.
\end{proof}

\section{Why the added coordinate cannot always be removed}

We recall precisely the two one-dimensional inputs.
Lowther's class of almost-continuous diffusions consists of strong
Markov c\`adl\`ag processes, continuous in probability, for which
two independent copies cannot cross without meeting. His
Theorems 1.3--1.4 \cite{Lowther} associate a unique such martingale
law $P_C$ to every weakly continuous scalar curve increasing in
convex order with constant mean. Here
\[
 C(t,k)=\int(x-k)_+\,\mu_t(dx)
\]
is its call-price function. Pointwise convergence $C_n(t,k)\to C(t,k)$
implies convergence of $P_{C_n}$ to $P_C$ in finite-dimensional
distributions. If each marginal has convex support, this fit is
continuous; the resulting continuous strong Markov formulation is
recorded in \cite[Theorem 2.2]{BLPS}.

Beiglb\"ock, Lowther, Pammer and Schachermayer prove the existence of
a continuous real Markov martingale with Brownian one-time marginals
which is not strong Markov \cite[Theorem 1.1]{BLPS}. In particular
its law differs from Brownian motion. Their Section 2 supplies one
construction by mixing two continuous strong Markov martingales
supported on complementary dense sets at each fixed positive time.
We use only the asserted existence of a continuous fake Brownian law.

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Choose such a fake Brownian martingale $M$. Since it differs in law
from Brownian motion and both have continuous paths, their
finite-dimensional distributions differ on some finite time horizon
$[0,T]$. Their coordinate sigma-fields determine the path laws.
The restriction of $M$ to this interval is square integrable because
$\E M_T^2=T$.

Suppose first that $W_1(\mu_t^n,N(0,t))\to0$ for every $t$.
The payoff $(x-k)_+$ is $1$-Lipschitz, so
\[
 C_n(t,k)\longrightarrow\E(B_t-k)_+
 \quad\text{for every }(t,k)\in[0,T]\times\R.
\]
Extend each curve constantly after $T$, and extend Brownian motion
by stopping it at $T$. Lowther's fitting theorem now applies on the
whole half-line. It yields martingale fits $Q_n$ whose
finite-dimensional distributions converge to the stopped Brownian
law, which is the canonical almost-continuous diffusion fit of the
limiting marginals. Restricting to $[0,T]$ gives the same conclusion.
Every $Q_n$ is square integrable there because its terminal marginal
is in $\mathcal P_2$. These fits cannot all converge in
finite-dimensional distributions to the chosen fake Brownian law.
If the marginals have convex support, the canonical fits are
continuous strong Markov, giving the final assertion.

Finally, the uniform $\Wsup$ approximation ruled out in the first
part of the theorem would imply $W_2$, hence $W_1$, convergence of
every one-time marginal to $N(0,t)$. The preceding argument therefore
contradicts it as well.
\end{proof}

The obstruction is already scalar and thus establishes the
necessity of an additional coordinate for a theorem covering all
continuous martingale targets in all dimensions. It does not assert
that every fixed $d$-dimensional target requires an additional
coordinate. The positive theorem concerns ordinary path-law
transport; it asserts neither preservation of a target filtration
nor convergence in an adapted transport topology.

\begin{corollary}[Failure of continuous fitting in every higher dimension]
\label{cor:no-continuous-selection}
Let $\mu$ be a marginal curve in $\mathcal P_2(\R^d)$ with two
 distinct continuous martingale laws. Put $\bar\mu_t=\mu_t\otimes\delta_0$.
Every rule that assigns a square-integrable c\`adl\`ag martingale fit
to each $W_2$-continuous peacock in $\R^{d+1}$ is discontinuous at
$\bar\mu$, from uniform $W_2$ convergence of marginal curves to
finite-dimensional convergence of path laws.

In particular, for each $D\ge2$ this discontinuity occurs at
$\bar\mu_t=N(0,t)\otimes\delta_0^{\otimes(D-1)}$. It persists if
the selection is defined only on It\^o-feasible curves, and the
approaching curves may have the positive analytic densities and smooth
bounded elliptic realizations of Theorem~\ref{thm:main}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} to each of the two distinct continuous
fits, obtaining two sequences of analytic marginal curves. By
\eqref{eq:marginal-convergence}, both sequences converge uniformly in
$W_2$ to $\bar\mu$. Every selected fit along each sequence converges
in $\Wsup$, and hence in finite-dimensional distributions, to the
corresponding embedded target law. These two laws are distinct, so they
cannot both equal the selected law at $\bar\mu$.

For the Gaussian example, use Brownian motion and the continuous fake
Brownian law above, add $D-2$ zero coordinates, and apply the first
assertion. The limiting marginal curve itself has the degenerate
Brownian It\^o realization, and each approximating curve is It\^o-feasible
by construction. Thus restricting the domain to It\^o-feasible curves
does not change the argument.
\end{proof}

The limiting Gaussian curve in this corollary is supported on a line.
The result does not assert discontinuity at an everywhere positive,
full-dimensional limiting marginal curve.

\end{document}